\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{lemma}{Lemma}
\usepackage{booktabs}
\usepackage{array}
\usepackage{listings}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{pdftitle={Re-proving native\_decide facts in Lean's kernel: a study of 16 public packages and a converter},
  pdfauthor={Tejasvi Singh Tomar},
  colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}
\newcommand{\vtotrate}{98.2\%}   
\newcommand{\vtotfail}{969}   
\newcommand{\vwoTVrate}{86.4\%}   
\newcommand{\vwoToprate}{68.5\%}   
\newcommand{\vmedian}{98.4\%}   
\newcommand{\vmean}{64.3\%}   
\newcommand{\vnhi}{10}   
\newcommand{\vnlo}{6}   
\newcommand{\vhimin}{95.1\%}   
\newcommand{\vlomax}{23.1\%}   
\newcommand{\vtraced}{231}   
\newcommand{\vuntraced}{738}   
\newcommand{\vresfail}{738}   
\newcommand{\vsamppkg}{26}   
\newcommand{\vsampfacts}{2,018}   
\newcommand{\vsamprate}{58.5\%}   
\newcommand{\vsampmedian}{99.6\%}   
\newcommand{\vsampmean}{70.3\%}   
\newcommand{\vsampwoBigrate}{75.9\%}   
\newcommand{\vconvsecmed}{2}   
\newcommand{\vconvsecpninety}{3}   
\newcommand{\vrssmed}{3.3}   
\newcommand{\vperfact}{52,725}   

\title{Re-proving \texttt{native\_decide} facts in Lean's kernel:\\
a study of 16 public packages and a converter}
\author{Tejasvi Singh Tomar}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Lean's \texttt{native\_decide} proves a decidable proposition by running compiled code and records the result
as an axiom. Mathlib forbids such axioms, and \texttt{lake check} and Comparator in Lean~4.35 reject them, as do
the independent proof checkers. NativeTrust re-proves the recorded facts in Lean's kernel, with only the
standard axioms and without editing the projects that contain them. Where a definition blocks kernel evaluation
and NativeTrust has a version proved equal to it (for example, a fuel-indexed form of well-founded recursion),
the converter evaluates a copy that uses that version. It then proves the copy equal to the original, usually by
congruence. With its default
settings it converts \vtotrate\ of 52,821 native facts in 16 public packages. The three largest packages hold
94\% of these facts; outside them it converts \vwoToprate. Nearly every converted fact needed nothing beyond
plain kernel evaluation. Two tools remove the native axioms that the kernel can prove within a budget: a
single import that makes each call of the tactic try the kernel first, and a source rewriter.
\end{abstract}

\section{Introduction}\label{sec:intro}

The tactic \texttt{native\_decide} closes a goal \(p\) by compiling the decision procedure
\(\mathtt{decide}\;p\) and running it. Since Lean~4.29 each use adds an axiom
\texttt{<decl>.\allowbreak\_native.\allowbreak native\_decide.\allowbreak ax\_\ldots{} : decide~p~=~true}; the tactics \texttt{decide +native} and
\texttt{bv\_decide} add similar axioms of the form \(e = \mathtt{true}\). A proof that uses one trusts Lean's compiler and
runtime and every \verb|@[implemented_by]| and \verb|@[extern]| implementation that the
computation reaches. Mathlib forbids the tactic. Both \texttt{lake check} and Comparator admit only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and the independent checkers
cannot check compiled evaluation at all. Even so, in October 2026, GitHub code search listed 585
repositories whose Lean files mention the tactic, 575 of which received pushes in 2026.

Other proof assistants make the same trade. Coq's \texttt{native\_compute} and Isabelle's evaluation by
generated code are fast because they trust a compiler, while proof by reflection with the kernel's own evaluation keeps
the kernel as the only judge, at the cost of evaluating in the kernel (Section~\ref{sec:related}). Lean's
kernel can evaluate decision procedures itself, as \texttt{decide +kernel} does, but code written for
compiled evaluation often stops it: recursion defined through \texttt{WellFounded.fix}, machine words, hash
maps and string processing. The tools we know of act on single uses of the tactic or on single files: they flag it, or replace it by a conventional proof
or, where the kernel already succeeds, by \texttt{decide +kernel}.

NativeTrust instead re-proves the recorded facts of whole projects in the kernel, without editing the projects. For
example:

\noindent\begin{minipage}{\linewidth}
\begin{lstlisting}
theorem t : (List.range 300).reverse.mergeSort = List.range 300 := by native_decide
#print axioms t          -- [propext, Quot.sound, t._native.native_decide.ax_1_1]
kernelize t              -- adds t.kernel, with the statement of t
#print axioms t.kernel   -- [propext, Quot.sound]
\end{lstlisting}
\end{minipage}
\texttt{List.mergeSort} is defined by well-founded recursion, which Lean turns into a term that the kernel
cannot evaluate (Section~\ref{sec:background}). The converter evaluates copies in which that term is replaced
by a version indexed by fuel, which falls back to the original definition when the fuel runs out and is proved
equal to it (Section~\ref{sec:fuel}). It then proves that the copies equal the originals, by congruence or,
where that fails, by comparing them directly (Section~\ref{sec:method}); here the whole conversion takes
0.4\,s. Where no replacement applies, it names the constant that
blocks evaluation if it finds one. For a whole project, the driver writes the new theorems into a kernel
supplement, one module for each module that names a native tactic. A theorem in any other module that uses an
original theorem keeps its native axioms, since the supplement does not rebuild it (Section~\ref{sec:driver}).

We ran the converter on the native facts of 16 public packages, chosen mostly for heavy use of the tactic, and
of a random sample of 70 repositories from GitHub code search. Each fact ran in its own process with fixed
limits of time and memory, and we classified the failures. The converter converts \vtotrate\ of the packages' 52,821
facts. In the random sample the median package converts \vsampmedian\ of its facts and the pooled rate is
\vsamprate\ (Section~\ref{sec:sample}). Most facts need no copy at all. For them the converter's
contribution is to handle whole projects, including the facts inside definitions and instances. Rewriting decision procedures by hand, so that the kernel can evaluate them, is the usual
alternative; the kernel versions that we built by hand for our own earlier results show how much that costs
and where the converter can replace it (Section~\ref{sec:inhouse}).

\paragraph{Contributions.}
\begin{itemize}
\item NativeTrust, a converter that re-proves native facts in Lean's kernel and writes a kernel supplement: for each module that names a native tactic, kernel-checked counterparts
  of the module's theorems whose native facts all convert. Its fuel-indexed replacement for well-founded
  recursion is proved equal to the original without reducing any accessibility proof.
\item An evaluation on 52,821 native facts in 16 packages and on a random sample of repositories, with an
  ablation of the converter's transformations and a classification of the failures.
\item Tools that remove unnecessary \texttt{native\_decide}: a one-import switch, a linter and a source
  rewriter with a per-fact budget. Opt-in options and add-ons for the facts that the default settings leave
  unconverted, among them a kernel-checked pipeline for \texttt{bv\_decide}.
\item Independent checks of three supplements and of samples from twelve packages, and a comparison with the
  hand-built kernel versions of our published results.
\end{itemize}
Section~\ref{sec:background} lists what stops kernel evaluation, Section~\ref{sec:method} describes the
converter and Section~\ref{sec:study} evaluates it. Sections~\ref{sec:remove} to~\ref{sec:inhouse} cover the
removal tools, the independent checks, the \texttt{bv\_decide} pipeline and the comparison with hand-built
kernel versions, and Sections~\ref{sec:related} to~\ref{sec:conclusion} discuss related work, lessons and
limitations.

\section{Background}\label{sec:background}

Lean's kernel evaluates closed terms by reduction, with built-in arithmetic on natural-number
literals, and \texttt{decide +kernel} relies on this evaluation. Four things stop kernel evaluation.
\begin{enumerate}
\item \emph{Well-founded recursion.} Lean~4.27--4.36 elaborate a definition whose termination
  measure is not a natural number into \verb|WellFounded.fix (Lean.opaqueId wf) F|. The kernel
  cannot unfold \texttt{opaqueId}, so it cannot evaluate, for example, \texttt{List.mergeSort}.
  Natural-number measures are elaborated into the fuel-based \texttt{WellFounded.Nat.fix}, which reduces.
\item \emph{Constants without a usable definition.} These include \texttt{partial} functions
  (opaque in the logic), C primitives declared \verb|@[extern]|, the platform word size behind
  \texttt{USize} and \texttt{HashMap}, and definitions that use \texttt{Classical.choice}
  computationally, such as \texttt{partial\_fixpoint} definitions (\texttt{Lean.Order.fix}).
\item \emph{Casts along propositional equalities.} \texttt{Eq.rec} along an equality proved with
  \texttt{propext} or \texttt{Quot.sound} does not reduce unless its two sides are definitionally
  equal; compiled code erases such casts.
\item \emph{Cost.} The kernel interprets terms by reduction, which is slower than running compiled
  code; within one declaration its caches grow with the length of the evaluation, and deep
  recursion can exhaust its stack.
\end{enumerate}

\section{Method}\label{sec:method}

\paragraph{Definitions.} A fact is \emph{converted} when NativeTrust produces a theorem with the
fact's statement (or its restatement over rebuilt definitions, Section~\ref{sec:inner}) that Lean's
kernel accepts within the time and memory limits of Section~\ref{sec:setup} and that depends only on the three
standard axioms. A \emph{blocking constant} is a constant at which kernel evaluation stops when it
is used for computation: an axiom (including \texttt{Classical.choice}, which the logic admits but
the kernel cannot compute with), an opaque constant (including \texttt{partial} and
\verb|@[extern]| functions without a definition), or a definition that needs one of these to
compute.

\paragraph{Copies and congruence.} For a native axiom \(e = \mathtt{true}\), NativeTrust copies
every definition that the evaluation of \(e\) can reach and that needs a change. Inside the copies
it replaces \texttt{WellFounded.fix} (Section~\ref{sec:fuel}) and any replacement registered by
the user (Section~\ref{sec:external}) by versions the kernel can evaluate. The kernel then checks
\(e' = \mathtt{true}\) by \texttt{rfl} for the copied term \(e'\), and \(e = e'\) is proved by
congruence from per-definition equations \(c = c'\).

\begin{lemma}\label{lem:copy}
Let the body of \(c'\) be the body of \(c\) with constants \(d_1,\dots,d_k\) written as \(d'_1,\dots,d'_k\),
where no \(d_i\) occurs in the type of \(c\) and the body of \(c\) with the \(d_i\) abstracted is well typed. If
\(d_i = d'_i\) for every \(i\), then \(c = c'\), by a proof whose type check need not evaluate either side.
\end{lemma}
\begin{proof}
Let \(M\) be the body of \(c\) with \(d_1,\dots,d_k\) abstracted, so that \(c\) unfolds to \(M\,d_1\cdots d_k\)
and \(c'\) to \(M\,d'_1\cdots d'_k\). Applying \texttt{congrArg} to \(M\) with the equations \(d_i = d'_i\), one
argument at a time, proves \(c = c'\); checking it unfolds \(c\) and \(c'\) once and compares their bodies up to
the abstracted constants.
\end{proof}
The converter proves the per-definition equations in dependency order by Lemma~\ref{lem:copy} where it applies;
the equations
\(d_i = d'_i\) are \texttt{fix\_eq\_fixFuel}, the proofs of registered replacements or earlier copy equations. Comparing an original closed term with its copy
directly could make the kernel evaluate both, so the converter does so only when congruence fails;
for the per-definition equations it then runs under a heartbeat bound. When nothing needs a change, this is plain kernel evaluation of \(e\). In the example of
Section~\ref{sec:intro}, the copies replace the \texttt{WellFounded.fix} in the definitions of
\texttt{List.mergeSort} and \texttt{List.merge} by \texttt{fixFuel}; \texttt{fix\_eq\_fixFuel} and \texttt{congrArg} prove each copy equal
to its original, the kernel evaluates the copied statement by \texttt{rfl}, and the original statement follows.
The converter made four copies there: one of \texttt{List.mergeSort} and three of definitions that it uses.

\subsection{Facts inside definitions and instances}\label{sec:inner}
Declarations such as
\begin{lstlisting}
def cert := ⟨…, by native_decide⟩
instance : Fact (Nat.Prime p) := by native_decide
\end{lstlisting}
\noindent put a native axiom inside data that other facts mention. Such facts are proved first, compiled to
their own modules, and reused by every later fact whose module imports them. A statement that
mentions such a definition is restated over its rebuilt copy. When the rebuilt declarations are
definitions or theorems, the two statements are definitionally equal by proof irrelevance, though not
expression-identical; a rebuilt \texttt{opaque} constant does not unfold, so a statement over it would be
a different proposition (Section~\ref{sec:driver} says what checks this). In the corpus of
Section~\ref{sec:study}, 342 facts sit inside definitions or instances; in the random sample, 34 do.

\subsection{Externally proved facts and proved replacements}\label{sec:external}
A declaration \verb|@[kernel_fact] theorem h : P| registers a proof of \(P\). A native fact
\(\mathtt{decide}\;P' = \mathtt{true}\) uses it when \(P'\) is syntactically equal to \(P\), or
definitionally equal at reducible transparency. The proof is then
\(\mathtt{decide\_eq\_true}\;h\), with the fact's own decidability instance, and the converter
rejects a registered proof that uses axioms beyond the standard three. We provide Pratt
certificates~\cite{pratt}, checked through Mathlib's Lucas primality theorem and a structurally
recursive modular exponentiation, for the field primes of common zero-knowledge and cryptographic
libraries: BabyBear, KoalaBear, Mersenne31, Goldilocks, BN254 (both fields), secp256k1 (both),
BLS12-381 \(r\) and Curve25519. The kernel checks a 256-bit certificate in 0.24--0.57\,s. Eight
corrupted certificates were rejected.

Similarly, a declaration \verb|@[kernel_replace] theorem t : @f = @g| registers \(g\) as a replacement for \(f\) inside
copies. The converter uses the body of \(g\) as it stands, so \(g\) must itself be evaluable. Long string
literals are replaced without any registration: in the decided term and in the copies of the fuel route, a
literal of 128 or more characters goes through a version of \texttt{String.ofList} that builds the byte array
in one step, proved equal to it. Its evaluation is then linear in the length, while on the original path a
non-repetitive literal costs time and memory quadratic in the length (Section~\ref{sec:classes}).

\subsection{Triage, bounded evaluation and splitting}\label{sec:triage}
A static pass lists the blocking constants that the evaluation can reach, with the chain of
definitions that leads to each. It follows every constant in definition bodies, including
higher-order arguments and instances, as the copies would. It does not enter theorems, and it skips panic
and trace messages, which kernel evaluation does not reduce. It does follow constants inside the proofs that
definitions contain, although evaluation never reaches them. Accessibility proofs, which the fallback route of
Section~\ref{sec:fuel} uses, are treated separately. The pass is designed
to over-approximate, but we have not proved that it does. When it finds a blocking constant,
evaluation is capped at 50,000 in the units of Lean's \texttt{maxHeartbeats} option
(\(5\cdot 10^{7}\) heartbeats), because a stuck evaluation can exhaust memory before it fails. A
capped run can fail for lack of budget and still count as blocked, so we re-ran a
sample without the cap (Section~\ref{sec:valid}). Checks of the form \(a \mathbin{\&\&} b\) or
\(\mathtt{List.all}\;l\;f\) are split into separate kernel declarations joined by small lemmas,
which reduces the memory each declaration needs. Before the converter searches for such split points, it tries
the whole term within a small budget, so that cheap terms need no search, and each step of the search has its
own budget. A bounded existential (\(\exists\, x < n\) or \(\exists\, x \in l\)) or a \texttt{List.any} is
checked at the witness that compiled code proposes, so a wrong witness only makes the check fail.

\subsection{Well-founded recursion by fuel}\label{sec:fuel}
\begin{lstlisting}
def fixFuelAux (hwf : WellFounded r) (F : ∀ x, (∀ y, r y x → C y) → C x)
    (n : Nat) : ∀ x, C x :=
  Nat.rec (fun x => WellFounded.fix hwf F x) (fun _ ih x => F x (fun y _ => ih y)) n
def fixFuel hwf F x := fixFuelAux hwf F 18446744073709551616 x
theorem fix_eq_fixFuel : @WellFounded.fix = @fixFuel
  -- induction on n, WellFounded.fix_eq
\end{lstlisting}
The auxiliary function \texttt{fixFuelAux} unfolds the functional \(n\) times and then falls back to
\texttt{WellFounded.fix}.

\begin{lemma}\label{lem:fuel}
For all \(n\) and \(x\), \(\mathtt{fixFuelAux}\;\mathit{hwf}\;F\;n\;x = \mathtt{WellFounded.fix}\;\mathit{hwf}\;F\;x\).
Hence \texttt{fix\_eq\_fixFuel} holds.
\end{lemma}
\begin{proof}
By induction on \(n\), using only \texttt{WellFounded.fix\_eq}. For \(n = 0\) the two sides coincide. For
\(n+1\) the left side is \(F\,x\,(\lambda y\,\_.\ \mathtt{fixFuelAux}\;\mathit{hwf}\;F\;n\;y)\), which the
induction hypothesis turns into \(F\,x\,(\lambda y\,\_.\ \mathtt{WellFounded.fix}\;\mathit{hwf}\;F\;y)\), the
right side of \texttt{WellFounded.fix\_eq}. Taking \(n = 2^{64}\), function extensionality gives the equation
of the two constants.
\end{proof}
No accessibility proof is reduced, and \texttt{Acc} is not eliminated into a type. Evaluation relies on the kernel's support for natural-number literals,
which turns a literal \(n>0\) into \(\mathtt{Nat.succ}\,(n-1)\) when a recursor is applied to it.
Hence \texttt{Nat.rec} on \(2^{64}\) unfolds one step per recursive call actually made, and an
evaluation that finishes never reaches the final \texttt{WellFounded.fix}. Outputs that rely on this were
accepted by nanoda, with its natural-number extension, and by con-ron. We call conversion through these copies the
\emph{fuel route}. Lemma~\ref{lem:fuel} applies to every definition built on
\texttt{WellFounded.fix}, but whether congruence can then bridge the copy depends on the
definition (Section~\ref{sec:durable}).

\paragraph{Proofs inside copies.} A copied body can contain proofs about the constants being
replaced: \texttt{Multiset.sort} is \texttt{Quot.liftOn} with a proof about
\texttt{List.mergeSort}, and \texttt{Nat.find} comes with \texttt{Nat.find\_spec}. A copy equals
its original only propositionally, so substituting inside such a proof makes it ill-typed. The
converter keeps these proofs as they are and transports them along the copy equations
(\texttt{Eq.mp}), and it proves the copy equation by dependent congruence, abstracting each
replaced constant together with its equation. This runs as a retry of the fuel route, after a first
attempt without it fails (Section~\ref{sec:durable}). The retry also keeps the original of a
definition whose copy would equal it (the unchanged-copy rule). Copies of definitions that also occur in types, such
as an instance inside the type of another definition, cannot be bridged this way;
Section~\ref{sec:retries} describes how the retry handles most of them.

The previous version of NativeTrust used a lazily unfolding accessibility proof (\(2^{64}-1\)
layers of \texttt{Acc.intro}, as in Coq's \texttt{Acc\_intro\_generator}), bridged by proof
irrelevance. It needs the kernel to reduce \texttt{Acc} proofs. Core PR~\#14892 (merged
14 October 2026, ``define well-founded recursion without large elimination of
\texttt{Acc}'')~\cite{pr14892} removes that reduction, and con-ron rejects the construction. When
the fuel route fails even with its retry and with the parametric route of Section~\ref{sec:retries}, the
converter falls back to the accessibility route, which works up to Lean~4.36, and records the fact as
\texttt{acc\_fallback}.

\subsection{Retries}\label{sec:retries}
Proof transport (Section~\ref{sec:fuel}) is one of several transformations that run only after a fact's first
attempt fails, so a fact that converts at its first attempt converts as it would without them. This
subsection describes the others.

Iterator-based string functions loop through \texttt{WellFounded.extrinsicFix\(_3\)}, and their iterator state
types are defined through an opaque constant (\texttt{Std.Internal.idOpaque}), so copies of the iterator
functions cannot be bridged by congruence. The library therefore replaces the string functions one level up:
it gives list-level versions of the iterator-based \texttt{String} functions that the failing facts use
(\texttt{toNat?}, \texttt{foldl}, \texttt{replace} with a string pattern, \texttt{contains}), proved equal
to the originals from core lemmas such as \texttt{String.Slice.foldl\_eq\_foldl\_toList}. A function generic in
its pattern is replaced for one pattern type: its applications are first folded into a specialized constant,
a definitional step.

A cast along an equality proved with \texttt{propext} or \texttt{Quot.sound} stops the kernel when its two
sides are not definitionally equal (Section~\ref{sec:background}), although no constant is missing, so the
static pass does not report it. A diagnostic follows the kernel's weak head normal
form into stuck recursors and names the cast and the definition that contains it. When the cast sits inside a
\texttt{Decidable} or \texttt{Fintype} instance, the converter builds a cast-free version of the instance (by
splitting the proposition with \texttt{casesOn}, by \texttt{decidable\_of\_iff} over the fields of a
structure, by \texttt{Fintype.ofFinset}, or by turning the cast into \texttt{decidable\_of\_iff}), proves it
equal to the original by \texttt{funext} and \texttt{Subsingleton.elim}, and retries. Both are kernel-checked,
and any value of a \texttt{Decidable} or \texttt{Fintype} type is correct by construction, so nothing new is
trusted.

Lemma~\ref{lem:copy} requires that no copied constant occurs in the type of \(c\). A definition that must be
copied can occur in types, as the instance \texttt{instSizer} does here through the field type of
\texttt{HasFmt}:

\noindent\begin{minipage}{\linewidth}
\begin{lstlisting}
instance instSizer : Sizer Nat where size n := ack 1 n  -- ack: well-founded recursion
structure Fmt (α : Type) [Sizer α] where enc : α → Nat
class HasFmt where fmt : Fmt Nat                        -- field type: @Fmt Nat instSizer
\end{lstlisting}
\end{minipage}
The copy of such a definition is not definitionally equal to it, so every type that mentions it changes, and
the copies around it no longer fit their original types. A further route, tried when the fuel route and its
retry fail, therefore makes the replacement parametric. The replaced constants
\(r\) (\texttt{WellFounded.fix}, registered replacements and cast-free instances) become variables: every
definition \(c\) whose value or type mentions one of them, or a definition rewritten in this way, gets a
generic version
\[c.\mathtt{gen} : \forall\,(F : T)\,(h : r = F),\ T_c[r \mapsto F,\ d \mapsto d.\mathtt{gen}\,F\,h],\]
whose type and value are rewritten together, so that the generic definitions fit each other for every \(F\).
Closed proofs are kept and cast along \(h\). Inductive types are not copied: where a constructor or field type
mentions a rewritten definition, values are re-wrapped field by field, which is the identity up to structure
eta at the original constants. The decided term \(e\) becomes \(E\,F\,h\).

\begin{lemma}\label{lem:param}
Let \(h_r : r = r'\) be the equation of the replacement \(r'\) of each replaced constant \(r\). Then
\(e = E\,r\,\mathtt{rfl}\) and \(E\,r\,\mathtt{rfl} = E\,r'\,h_r\).
\end{lemma}
\begin{proof}
With \(F = r\) and \(h = \mathtt{rfl}\), every generic definition unfolds to its original, since casts along
\texttt{rfl} reduce and the re-wrapping of fields is the identity up to structure eta; so \(e\) and
\(E\,r\,\mathtt{rfl}\) are definitionally equal. The generic definitions are well typed for every \(F\), so
abstracting one replaced constant together with its equation and applying dependent congruence along \(h_r\)
replaces \(r\) by \(r'\); one constant at a time, this proves the second equation.
\end{proof}
\noindent The kernel then evaluates \(E\,r'\,h_r\) to \texttt{true}, and the original fact follows. The retry
of the fuel route also copies neither type formers nor proofs, and it transports proofs nested inside types as
in Section~\ref{sec:fuel}.

\texttt{USize} depends on the opaque word size \texttt{System.Platform.\allowbreak getNumBits}, and so do
\texttt{HashMap} and \texttt{HashSet} through it; core proves that the word size is 32 or 64. A retry evaluates a term that
reaches it once for each value and joins the two kernel proofs by cases; a result that differs between the
two word sizes is not proved. Because the kernel computes with numerals only in closed terms, each case is
first checked on a copy in which the hypothesis on the word size is replaced by a closed stand-in, and this
copy never enters a proof. Hash maps keyed by strings remain out of reach, since \texttt{String.hash} has no
definition.

\subsection{Options and add-ons}\label{sec:options}
Four options are off by default. With \texttt{stage}, intermediate values of a computation are computed by
compiled code, proved one by one in the kernel as separate lemmas, and joined by a kernel-checked bridge, so
that no single declaration evaluates the whole computation; compiled code only proposes the values, as it
proposes witnesses in Section~\ref{sec:triage}, and the axioms of the final theorem are checked. The option \texttt{csimp} uses the proved equations that Mathlib
registers for its compiled code (a product formula for binomial coefficients, trial division up to the least
factor, binary-splitting factorials) as replacements. With \texttt{propSplit}, a proposition is checked along
its logical structure: conjunctions and bounded quantifiers are split into parts, and a disjunction is checked
at the disjunct that compiled code names. With \texttt{shards}, the parts of a split check go into separate
modules, compiled in parallel and joined by a module that checks every imported statement.

Add-ons extend the converter for particular facts. The kernel-checked pipeline for \texttt{bv\_decide}
(Section~\ref{sec:bvd}) rebuilds the user's theorem with a kernel-checked proof in place of its native fact.
The add-on for \verb|@[csimp]| equations and the package add-ons, each written for one package, are modules
that the driver imports on request; they register proofs with \verb|@[kernel_fact]| or proved replacements
(Section~\ref{sec:external}), for example primality proofs for the primes that a
package uses, or a replacement for a package's tokenizer.

\subsection{Driver and supplement}\label{sec:driver}
The driver, \texttt{lake exe ntrust}, runs one process per fact under a wall-clock limit and an
address-space cap, proves facts inside definitions and instances first, and writes three outputs. The first is a
report with one line per fact. The second is a \emph{kernel supplement}: one module per source
module that names a native tactic, with a theorem \(T.\mathtt{kernel}\) for every theorem \(T\) of that module that depends,
directly or through other declarations, on a native fact, provided all those facts were converted;
theorems of other modules get none.
The third is the list of pairs \((T, T.\mathtt{kernel})\) for Comparator. Inside a file, the command
\texttt{kernelize}~\(T\) adds \(T.\mathtt{kernel}\) for one theorem, as in the example of
Section~\ref{sec:intro}. The static pass also drives a linter (Section~\ref{sec:remove}).

\paragraph{What is trusted.} The converter itself is not trusted. By the definition at the start of this
section, the theorem of a converted fact is accepted by Lean's kernel and uses only the standard axioms, and
registered proofs, replacements and add-ons enter only as kernel-checked theorems. Whether a new theorem states the original fact
is a separate question. The converter declares each \(T.\mathtt{kernel}\) with \(T\)'s type, except for
statements restated over rebuilt definitions (Section~\ref{sec:inner}); the statement check of
Section~\ref{sec:checks} confirms the statements of the three supplements checked there, and the pairs written
for Comparator allow the same comparison for any supplement. Lemmas~\ref{lem:copy}--\ref{lem:param} explain
why the proofs exist and why their checks are cheap; soundness does not depend on them. The static pass, the diagnostics and the budgets decide only what is tried, so an error in them can cost
conversions or mislabel a failure, but it cannot produce a wrong theorem.

\section{Evaluation}\label{sec:study}

\subsection{Setup}\label{sec:setup}
\paragraph{Corpus.} We examined 30 public repositories (Appendix~\ref{app:repos}). They were the
repositories with the most files that mention \texttt{native\_decide} in code search, plus research
developments, a corpus of AI-written formalizations, and software-verification projects. Sixteen
packages contain native facts that build at their pinned toolchain (Lean~4.28--4.35); rs-mca has 8
sub-projects, which we count as one package. In our setup, 546 modules did not build, 263 of them in
TrainVerify, and the artifact lists all of them. Facts in those modules are not counted.

\paragraph{Unit and limits.} The unit is one native fact: one native axiom on Lean~\(\ge\)4.29, or
one use of \texttt{Lean.ofReduceBool} on Lean~4.28. A single tactic call can produce several facts
(e.g.\ under \texttt{all\_goals}). The per-fact driver measured \vperfact\ facts: 52,523 from
\texttt{native\_decide}, 197 from \texttt{decide +native} and 5 from \texttt{bv\_decide}. A
per-theorem driver measured the other 96, in six rs-mca sub-projects on Lean~4.28, where the facts are
uses of \texttt{Lean.ofReduceBool} rather than axioms. Each
fact ran in its own process with a 900\,s wall-clock limit and a 48\,GiB address-space cap, with many
processes in parallel (Appendix~\ref{app:repro}); facts that failed for time or memory were re-run with
3,600\,s and 96\,GiB (the heavy pass).

\paragraph{Runs.} The numbers in this section come from the library in the artifact (the final run). The
tables also give, as a baseline, an earlier run of the same facts with the same driver and limits but older
builds of the library, which lacked the long-literal rewriting, the search budgets, the witness checks and
most of the retries, and differed in the triage (Appendix~\ref{app:repro}). All runs used 96-core cloud
machines with 743\,GiB of memory.

\subsection{Results}
Table~\ref{tab:results} lists the packages and the facts converted in the final run and in the baseline run.
In the final run, \vnhi\ packages convert at least \vhimin\ of their facts, and the other \vnlo\ convert at
most \vlomax. Per package, the median rate is \vmedian\ and the mean \vmean. The pooled rate is
\vtotrate, but TrainVerify contributes 86.6\% of all facts. Without it the pooled rate is \vwoTVrate, and
without the three largest packages it is \vwoToprate. In both the corpus and the random sample, every fact
that the baseline run converted converts again. A converted fact took a median of
\vconvsecmed\,s including the import (90th percentile \vconvsecpninety\,s), with a median peak memory of
\vrssmed\,GiB. These medians mostly reflect TrainVerify. No evaluation in the corpus that finished reduced
to \texttt{false}.

\begin{table}[t]\centering\small
\begin{tabular}{llrrrr}\toprule
package & domain & facts & baseline & final run & rate\\\midrule
TrainVerify (distributed-training graphs) & software & 45,720 & 45,707 & 45,714 & 99.99\%\\
cvc5/logos (checker for cvc5 proofs) & software & 2,185 & 2,185 & 2,185 & 100\%\\
Humanfia IChO 2026 (AI-written) & chemistry & 1,864 & 1,860 & 1,863 & 99.9\%\\
formal-conjectures & mathematics & 690 & 664 & 677 & 98.1\%\\
longfellow-zk (Lean model) & software & 690 & 626 & 656 & 95.1\%\\
asi-stack-book & software & 392 & 383 & 391 & 99.7\%\\
rs-mca (8 sub-projects) & mathematics & 107 & 104 & 106 & 99.1\%\\
sounio & software & 77 & 70 & 76 & 98.7\%\\
lido-srv3 proof closure & software & 70 & 70 & 70 & 100\%\\
cedar-spec & software & 26 & 10 & 26 & 100\%\\
\midrule
BerryEsseen & mathematics & 579 & 2 & 5 & 0.9\%\\
Strata & software & 286 & 66 & 66 & 23.1\%\\
clean (zk circuits) & software & 120 & 17 & 17 & 14.2\%\\
aks & mathematics & 7 & 0 & 0 & 0\%\\
sorting-network & mathematics & 7 & 0 & 0 & 0\%\\
aeneas & software & 1 & 0 & 0 & 0\%\\
\midrule
total & & 52,821 & 51,764 & 51,852 & 98.2\%\\\bottomrule
\end{tabular}
\caption{Native facts converted automatically per package, in the baseline run and in the final run; the
rate is the final run's.}\label{tab:results}
\end{table}

\subsection{What stops the rest}\label{sec:classes}
Table~\ref{tab:classes} classifies the \vtotfail\ facts that the final run does not convert, next to the
baseline run's 1,057. A failure is \emph{traced} when a reachable blocking constant or a stuck construct was
identified, and its class names that constant or construct. In the final run, \vtraced\ failures are traced
and \vuntraced\ are not.

\begin{table}[t]\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{6.4cm}rr>{\raggedright\arraybackslash}p{5.0cm}}\toprule
class (constants reached) & baseline & final & packages (final run)\\\midrule
iterator-based string functions (\texttt{WellFounded.extrinsicFix\(_3\)}; iterator state types
defined through \texttt{Std.Internal.idOpaque}) & 585 & 0 & \\
Lean's metaprogramming layer (\texttt{partial} parser, \texttt{PersistentHashMap}, unsafe
implementations, \texttt{partial\_fixpoint}), \texttt{HashMap}, \texttt{USize} & 220 & 220 & Strata\\
casts along equalities proved with \texttt{propext} or \texttt{Quot.sound}, inside decidability
instances$^*$ & 13 & 0 & \\
C primitives and platform constants (an \texttt{mmap} data loader, \texttt{Float},
\texttt{USize}) & 6 & 6 & aks 2, sorting-network 2, sounio, aeneas\\
the LRAT parser of \texttt{bv\_decide} (\texttt{partial}, hashing) & 1 & 5 & clean 4, asi-stack-book 1\\\midrule
time, memory or recursion-depth limit reached & 230 & \vresfail & BerryEsseen 574, clean 99, longfellow-zk 34, formal-conj.\  13, TrainVerify 6, aks 5, sorting-network 5, Humanfia 1, rs-mca 1\\
not classified (earlier driver version) & 2 & 0 & \\\midrule
total & 1,057 & \vtotfail & \\\bottomrule
\end{tabular}
\caption{The facts not converted, in the baseline run and in the final run. The first five classes are
traced. $^*$Found by a diagnostic added after the baseline run.}
\label{tab:classes}
\end{table}

\paragraph{Strings.} In the baseline run the largest class came from string processing at check time.
BerryEsseen stores its cover certificates as strings and parses them inside the decided term, and 569 of its
579 facts were blocked there. The 16 cedar-spec failures were parsing tests, while every native fact that
cedar-spec uses inside proofs converted. The class is empty in the final run. With the string replacements of
Section~\ref{sec:retries}, all 16 cedar-spec facts convert, and BerryEsseen's facts are no longer blocked but
run out of memory. Each of its checks parses certificate literals of up to 100\,KB in the kernel, and memory
grows steadily until the cap: the checks stop at 48\,GiB after a median of 121\,s. In the heavy pass they stop
at 96\,GiB after a median of 233\,s, and one of 567 converts. Package add-ons and sharding convert all of them,
although the add-ons have runs longer than the time limit (Section~\ref{sec:closing}). In a trial that applied the replacements in the first attempt instead of a retry,
Strata copied formatting code that its facts reach but never run, and 32 of the 66 Strata facts that convert
timed out.

\paragraph{String literals.} A literal is unfolded to \texttt{String.ofList}, whose bytes come
from \texttt{List.\allowbreak toByteArray}, a left fold of \texttt{Array.push}; each \texttt{Array.push}
appends to the end of the array's list. For prefixes of one of BerryEsseen's certificate literals,
in files that import nothing, computing the UTF-8 size in the kernel takes 21\,s and 4.4\,GiB at 1,000
characters; at 2,000 characters it takes 84\,s and 15.6\,GiB (with a raised \texttt{maxRecDepth}). A synthetic non-repetitive literal of 1,000
characters in a file that imports nothing behaves the same (19\,s, 4.4\,GiB), and so does a fold of
\texttt{Array.push} over the same bytes without any string. Peak memory fits 0.45\,GiB plus
48.6\,KiB per byte plus 8.27\,KiB per distinct substring of the bytes (64 runs, worst error 2.1\%),
so repetitive literals are cheap and non-repetitive ones quadratic; by this fit, BerryEsseen's
7,824-character literal would need about 240\,GiB. Replacing only \texttt{List.toByteArray} by the one-step
version of Section~\ref{sec:external} makes the cost linear: for
\texttt{d.utf8ByteSize > 0} on the same literals, the kernel needs 23, 36, 67, 131 and 257\,MiB at
500, 1,000, 2,000, 4,000 and 8,000 characters, against 1.0, 4.0 and 15.9\,GiB at 500, 1,000 and
2,000 characters on the original path, and at most 1\,s. Both sets of figures are measured above the
1.5\,GiB of a file that imports Lean and does nothing else. The cause is therefore the
\texttt{Array.push} fold in \texttt{List.toByteArray}, which the library's one-step version
(Section~\ref{sec:external}) avoids. Core's string-equality simprocs were changed in March 2026 so that their
proofs no longer make the kernel run the UTF-8 encoding~\cite{pr12887}, but other evaluations of literals still
take this path.

\paragraph{Casts.} Thirteen facts stopped at a cast in the baseline run. The decidability instances involved
were built with \verb|simp <;> infer_instance| (asi-stack-book), come from Mathlib's \texttt{Fintype}
instance for the edge sets of simple graphs, or are derived for a quotient type
(\texttt{Nat.Partition}). With cast-free instances (Section~\ref{sec:retries}), all 13 convert in the final
run. In formal-conjectures' copy of Mathlib, 61 of the 84 such instances that hold a cast of data get a
cast-free version.

\paragraph{The rest.} Strata's checker runs through Lean's parser and environment infrastructure, and the
kernel cannot evaluate its \texttt{partial} functions, persistent hash maps, unsafe implementations and
\texttt{partial\_fixpoint} definitions. A package add-on converts the 34 Strata facts that are blocked by hash
maps keyed by strings (Section~\ref{sec:closing}). The six C-level failures load data through a project-specific
\texttt{mmap} extern, call \texttt{Float} functions, or use \texttt{USize}. All five \texttt{bv\_decide}
facts stop at their LRAT parser, and the pipeline of Section~\ref{sec:bvd} converts them.

\paragraph{Resources.} For resource failures the driver records no blocker: either none is reachable, or the
run reached its limit before the static pass reported. Besides BerryEsseen's certificate parsing (above),
clean's facts depend on instances \verb|Fact (Nat.Prime p)| proved by \texttt{native\_decide} and stop at the
kernel's recursion depth, as do 21 longfellow-zk facts that evaluate Mathlib's binomial coefficient by Pascal's
rule, about 8.7 million levels deep. In the baseline run, 569 of the 638 time and memory failures outside our
repository (228 in the corpus, 410 in the sample) had run out in the meta-level search for split points rather
than in the kernel; the budgets of Section~\ref{sec:triage} address this. Of these 638, the final run converts
276, and the options and add-ons raise the number to 534 (Section~\ref{sec:closing}).

The other 104 are mostly beyond kernel evaluation as it stands. In 32 of them a decision procedure builds an
array by repeated \texttt{push}, and since an array is a list in the kernel, each push copies it (one cSHAKE
circuit of 607,242 gates takes about \(1.8\cdot 10^{11}\) list steps to build). Another 18 decode a
serialized term of 566\,KB (about \(10^{13}\) steps), ten facts of aks and sorting-network read certificate
strings of up to 2.95\,GB, and six facts evaluate multi-scalar multiplications on an elliptic curve; four of
these six perform 2,048 scalar multiplications of about 12\,s each. Seven longfellow-zk facts check
certificates in exact rational arithmetic.

\subsection{Validation and ablation}\label{sec:valid}
\paragraph{Labels without the cap.} With the cap switched off, 20 randomly sampled Strata facts labeled
blocked fail again in the final run. In the baseline run the check covered 56 facts: 20 sampled from each of
BerryEsseen and Strata, and all 16 of cedar-spec. All of them failed; the BerryEsseen facts failed at once,
with the kernel stuck on the same opaque constant. The BerryEsseen and cedar-spec facts are no longer blocked.

\paragraph{Ablation.} We re-ran the final run's conversions outside definitions and instances with
well-founded replacement and splitting switched off: 51,376 of its 51,513 such conversions, all but those of
the per-theorem driver and those made only in the heavy pass. This is close to applying \texttt{decide +kernel} to each fact, except that facts inside definitions and
instances are still rebuilt first. In this run, 51,344 converted again. The 32 that did not are six
TrainVerify facts that need splitting and 26 facts blocked at \texttt{WellFounded.fix} (18 in
formal-conjectures, five in cedar-spec, two in BerryEsseen and one in cvc5/logos). Without splitting, five of
the TrainVerify facts are capped and run out of budget, because the static pass finds a constant of Mathlib's
real numbers reachable from the whole check, and the sixth runs out of memory. A fact that converts without
the replacement never evaluates a definition built on \texttt{WellFounded.fix}, since the kernel cannot
unfold \texttt{opaqueId} (Section~\ref{sec:background}). All 1,772 of these conversions that made well-founded copies were also run without
the replacement, and the same 26 failed. The other 49,604 conversions made no such copies.

\subsection{A random sample of repositories}\label{sec:sample}
The corpus is a selection that favors heavy users. As a check, we sampled from the 585
repositories that GitHub code search returned for \verb|native_decide language:Lean| in October
2026. We excluded 35 repositories we had examined or inspected before (24 of the 30 in the corpus
and 11 others) and 40 repositories whose size, as GitHub reports it, is at least 400,000\,KB. There were no forks or
archived repositories. From
the remaining 510 we drew 70 with a fixed seed (20261023). Of the six corpus repositories not
excluded, two are not in the frame (Humanfia's and alphaproof-nexus) and four could be drawn. Only
cedar-spec was drawn, and its results in the sample match those in the corpus. Packages
pinning Lean older than 4.27 are not supported and were skipped (14 packages in 9 repositories). The
others were run with the same driver and limits, except one repository, which our scripts did not run
because they did not recognize its toolchain name (three uses of \texttt{native\_decide}). Native facts that
build occur in \vsamppkg\ packages, \vsampfacts\ facts in all. In the final run the per-package median is
\vsampmedian\ and the mean \vsampmean; the pooled rate is \vsamprate. Our own package dominates the pooled
rate, because 420 of its 534 facts stop at a resource limit; without it the rate is \vsampwoBigrate. Of the 838
failures, 509 hit memory, time, stack or recursion-depth limits, and 420 of these are in our own package. The
traced ones reach the LRAT parser of \texttt{bv\_decide} (203, in VeIR, Radix and tacenta), \texttt{partial}
functions and while loops (70), iterator-based string functions (25) and \texttt{WellFounded.fix} (17). The
25 iterator-string facts also reach partial functions, which have no equations in the logic, such as Lean's
JSON parser. The retries of Section~\ref{sec:retries} convert all 14 facts of ninegates, which reach the
platform word size, and the four facts of Zag and minidregg whose copied definitions occur in types;
BobDyLean's 13 such facts stay blocked. Lean-regex's two facts, which the baseline run had among the
iterator-string failures, now run out of memory, and a package add-on converts them
(Section~\ref{sec:closing}). One fact, in a test module for compiled overrides, evaluates to \texttt{false} in the kernel;
NativeTrust reports it and produces no proof.

\subsection{Robustness to core PR~\#14892}\label{sec:durable}
Among the evaluations in the final run, core PR~\#14892 can affect only those that run well-founded
recursion. The converter made well-founded copies for 1,775 converted facts. Each of these facts copies
definitions of its own project, and 71 also copy definitions of core or Mathlib (29 and 13 distinct
definitions), such as \texttt{String.splitOn}, \texttt{String.trimAscii}, \texttt{List.merge},
\texttt{List.mergeSort} and \texttt{Array.qsort}. Of the 1,775 facts, 28 evaluate the recursion: the 26 of
the ablation (Section~\ref{sec:valid}), one BerryEsseen fact that converts only in the heavy pass, and one
rs-mca fact of the per-theorem driver, which the ablation does not cover; each of the last two fails without
the replacement. Without the proof transport of the retry (Section~\ref{sec:fuel}), congruence cannot
bridge the copies of 15 formal-conjectures facts, which would then convert only through the accessibility
route. With it, 51,824 of the 51,852 conversions never evaluate a definition built on
\texttt{WellFounded.fix}, and the other 28 do so on the fuel route; none uses the accessibility route.

The corpus packages pin Lean~4.28--4.35 and cannot be built on a nightly. On the nightly of 22 October 2026,
which contains PR~\#14892, the fuel route converts \texttt{List.mergeSort} and a lexicographic Ackermann
function. On that nightly the accessibility route fails on \texttt{List.mergeSort}, tested by itself in a file
of its own, where it gets stuck at \texttt{Classical.choice}; on Lean~4.34 it succeeds. For comparison, plain
\texttt{decide +kernel} fails on both toolchains.

\subsection{Options and add-ons}\label{sec:closing}
We ran the options and add-ons of Section~\ref{sec:options}, with the final library, on the facts that the
final run does not convert. Table~\ref{tab:ext} shows their combined effect (a) and the facts that each of
them converts (b). With all of them, and counting BerryEsseen's runs beyond the time limit,
52,599 of the corpus's 52,821 facts convert (99.6\%); without the three largest packages, 92.8\% convert.

\begin{table}[tp]\centering\small
{\itshape (a) Share of the facts converted as groups of extensions are added from left to right}\par\smallskip
\setlength{\tabcolsep}{5pt}
\begin{tabular}{lrrrrr}\toprule
 & baseline & final run & general add-ons & options & package add-ons\\\midrule
corpus, pooled & 98.0\% & 98.2\% & 98.2\% & 98.4\% & 99.6\%\\
corpus without the three largest & 65.9\% & 68.5\% & 69.2\% & 73.0\% & 92.8\%\\
corpus, per-package median & 90.8\% & 98.4\% & 98.5\% & 99.0\% & 99.5\%\\
random sample, pooled & 44.9\% & 58.5\% & 67.9\% & 68.1\% & 69.0\%\\
random sample, per-package median & 77.8\% & 99.6\% & 100.0\% & 100.0\% & 100.0\%\\
\bottomrule
\end{tabular}

\bigskip
{\itshape (b) Facts converted by each extension}\par\smallskip
\setlength{\tabcolsep}{6pt}
\begin{tabular}{llr>{\raggedright\arraybackslash}p{5.2cm}}\toprule
 & extension & facts & packages\\\midrule
general add-ons & \texttt{bv\_decide} pipeline & 196 & VeIR 188, clean 4, tacenta 3, asi-stack-book 1\\
 & \verb|@[csimp]| add-on & 16 & longfellow-zk 15, formal-conjectures 1\\\midrule
options & \texttt{propSplit} & 4 & rimalloc 3, Humanfia 1\\
 & \texttt{stage}, \texttt{csimp}, \texttt{propSplit}, up to 16 parts & 108 & clean 99, formal-conjectures 5,
 longfellow-zk 3, goya 1\\
 & \texttt{shards} & 15 & BerryEsseen 8, longfellow-zk 4, TrainVerify 3\\\midrule
package add-ons & tokenizer replacement & 307 & BerryEsseen\\
 & covers parsed once per certificate & 259 & BerryEsseen\\
 & primality proofs by \texttt{norm\_num} & 99 & clean\\
 & hash-map lookups as array scans & 34 & Strata\\
 & fast binomial coefficient & 18 & longfellow-zk\\
 & \texttt{DecidableEq} instance & 12 & BobDyLean\\
 & list version of a graph linearization & 4 & minidregg\\
 & Pratt primality certificates & 3 & formal-conjectures\\
 & linear checks of a case-fold table & 2 & lean-regex\\\bottomrule
\end{tabular}
\caption{Opt-in extensions, run on the facts of the corpus and the random sample that the final run does not
convert. In (a) the final run includes the heavy pass (3,600\,s, 96\,GiB). The add-ons and options ran at 900\,s
and 48\,GiB per process, sharded checks at these limits per module; many of BerryEsseen's package add-on runs
took longer, and two VeIR facts converted by the \texttt{bv\_decide} pipeline as modules of 3,600\,s each. In
(b) some facts convert with more than one extension; (a) counts each fact once.}\label{tab:ext}
\end{table}

Most of what the options achieve comes from \texttt{csimp}. With \texttt{stage}, \texttt{csimp} and
\texttt{propSplit} together and up to 16 parts per check, 108 facts convert, and \texttt{csimp} alone converts
105 of them, among them clean's 99 primality facts, through the equation that Mathlib proves for its compiled
least-factor search. Mathlib's binomial coefficient needs a better formula than Pascal's rule. A package add-on
with a fast binomial coefficient converts 18 of longfellow-zk's 21 binomial facts, and the \verb|@[csimp]|
add-on converts 15 of these 18 through Mathlib's proved product formula. The other three convert with
\texttt{csimp} together with \texttt{propSplit} and 16 parts. Given 3,000\,s instead of 900\,s, the options convert three more
TrainVerify facts; the heavy pass or sharding also converts each of them. Staging alone converts none of these
facts, and on two facts each of aks and sorting-network it stops the process, because compiled code for one of
their externs is not available to it. Nor does it reach the large computations
of Section~\ref{sec:classes}: in most of the 80 facts of the baseline run that compare large computed values,
the staged parts are themselves too expensive.

Sharding splits BerryEsseen's eight chunks of exact rational checks into their 176 conjuncts each. It splits
four longfellow-zk certificates and three TrainVerify facts into at most 64 modules each (33 to 64 in these
runs).
Each combined theorem depends only on the standard axioms, checked in a fresh process. Sharding does not help
facts whose first part already exhausts memory, such as BerryEsseen's covers and our own package's boxes: in
each, all 8 sampled facts failed in their first part, and the other 970 such facts were not sharded. It also
cannot use a native fact nested inside the checked one (12 minidregg facts).

For BerryEsseen, two package add-ons, a replacement for the tokenizer and one that parses the covers once per
certificate, convert all 566 facts that are left after the final run and sharding. In all, they converted
569 facts (310 with the tokenizer replacement and 259 covers), three of which the final run also converts.
These conversions took 740.5 CPU-hours, and no process needed more than 42.4\,GiB, but most ran longer than the
time limit: 240 of the 310 tokenizer conversions took longer than 900\,s, 144 of them more than an hour, and
255 of the 259 covers took longer than 900\,s along their longest chain of parts compiled in parallel (median
1,073\,s). All the parts of a cover took a median of 7,144\,s together.

\section{Removing unnecessary \texttt{native\_decide}}\label{sec:remove}
The ablation (Section~\ref{sec:valid}) leads directly to a tool. Importing \texttt{NativeTrust.KernelFirst} registers elaborators for
\texttt{native\_decide} and \texttt{decide +native} that Lean tries before its built-in ones. Each
call first runs the static pass and, if no blocking constant is reachable, builds the same auxiliary
lemma as \texttt{decide +kernel} and lets the kernel check it within a heartbeat budget (2,000 in
\texttt{maxHeartbeats} units by default). If the kernel proves the goal, that is the proof, with
no native axiom. Otherwise the state is restored and Lean's native path runs, so the call
behaves as before, and an info message gives the reason. No call is edited. The kernel attempt
adds only a declaration that Lean's kernel checks.

On unmodified sources, adding only this import removed every native axiom from lido-srv3 (723
modules, 70 to 0) and from cvc5/logos's 10 largest modules (1,043 to 0). Building took about the
same time with and without the import: 343\,s and 345\,s for lido-srv3, and 187.6\,s and 184.7\,s for the
cvc5/logos modules. Where kernel checks are expensive it costs more: codegraff, a small package from the
random sample, took 17\,s instead of 2.6\,s. The module imports Lean, and through it Lean's
\texttt{Std} library, into every importer. In codegraff, six structure literals written in the
shorthand \verb|{ a, b }| were then elaborated as set notation, because \texttt{Std} has generic
\texttt{Insert} and \texttt{Singleton} instances; importing Batteries, Aesop or Mathlib has the same
effect, and a type ascription fixes each literal. For projects that cannot take that import,
\texttt{NativeTrust.KernelFirstLite} is the same switch as two macros that import nothing beyond
Lean's prelude, without the static pass, options or reports: codegraff builds unchanged with it
(88 to 23 native axioms), and lido-srv3 loses the same 70 axioms. Its build then takes 421\,s instead of
the 360\,s of that run's unmodified build (343\,s in the run of the full switch), because a call that
the kernel cannot check spends the budget before it falls back.

For projects that want no dependency on NativeTrust, a source rewriter (\texttt{ntrust migrate})
replaces a \texttt{native\_decide} by \texttt{decide +kernel} when plain kernel evaluation proves all its facts
within a per-fact budget (2,000, as for the switch, by default), so expensive facts stay native.
Unlike AXLE's tool for single files (Section~\ref{sec:related}), \texttt{ntrust migrate} works on a whole
project: it rewrites the sources in place, keeping the
originals, and rebuilds the project. It reverts each replacement that fails, that leaves a module
building past a round's time limit (900\,s by default), or that makes a module's build more than twice
as slow, and then checks the remaining axioms. The per-fact budget and the slowdown limit can be
switched off, but the time limit cannot. Table~\ref{tab:migrate} shows six corpus
packages with the default limits and without them. Under the default limits the rewriter replaced 2,058 of
the 2,339 uses, including those in examples, and without the limits it replaced 2,220; with the heartbeat limits of four declarations lifted as
well, Humanfia goes from 1,864 native axioms to 4. Every rewritten package builds, and the native
axioms that remain are exactly those of the facts whose uses were kept. Without the limits, build time
fell on cvc5/logos, where compiling the decision procedures for \texttt{native\_decide} cost more than
the kernel checks. It was level on asi-stack-book and rose where single facts are expensive to evaluate
in the kernel, about thirtyfold in sounio. With the defaults no build took more than 1.1
times as long.

\begin{table}[t]\centering\small
\begin{tabular}{lrrrrr}\toprule
 & native axioms & \multicolumn{2}{c}{defaults} & \multicolumn{2}{c}{without limits}\\
package & before & after & build wall time (s) & after & build wall time (s)\\\midrule
lido-srv3 & 70 & 0 & 7.1 $\to$ 7.8 & 0 & 7.8 $\to$ 15.6\\
cvc5/logos & 2,185 & 3 & 1,740 $\to$ 1,693 & 1 & 1,855 $\to$ 1,717\\
Humanfia IChO 2026 & 1,864 & 194 & 93.6 $\to$ 95.3 & 145 & 94 $\to$ 470\\
asi-stack-book & 392 & 10 & 22.2 $\to$ 21.9 & 10 & 29.7 $\to$ 28.7\\
sounio & 77$^a$ & 35 & 4.3 $\to$ 4.2 & 7 & 6.8 $\to$ 205\\
formal-conjectures & 690 & 126 & 31.6 $\to$ 33.9 & 111 & 45 $\to$ 211\\\midrule
total & 5,278 & 368 & & 274 & \\\bottomrule
\end{tabular}
\caption{Rewriting \texttt{native\_decide} as \texttt{decide +kernel} (\texttt{ntrust migrate}) in six
corpus packages, with the default limits (a per-fact budget of 2,000 and a slowdown limit of 2) and
without them, in separate runs; both runs also limit the time of a build round. Build times are clean rebuilds of the affected modules, with the same
job count before and after. $^a$Not counting 664 uses in modules that the original build does not build.}\label{tab:migrate}
\end{table}

\begin{table}[t]\centering\small
\begin{tabular}{lrrrr}\toprule
 & native axioms removed & uses replaced & builds & build time\\\midrule
\texttt{ntrust migrate}, defaults & 30.1\% / 25.0\% & 28.1\% / 47.2\% & 23 of 24$^a$ & 0.99 / 1.00\\
\quad without budget or slowdown limit & 53.6\% / 75.9\% & 50.0\% / 80.7\% & 23 of 24$^a$ & 5.4 / 1.9\\
one-import switch, budget 2,000 & 35.5\% / 27.3\% & & 21 of 24$^b$ & 1.3 / 1.2\\
\quad budget 20,000 where needed & 48.4\% / 39.8\% & & & \\\bottomrule
\end{tabular}
\caption{Removing native axioms from the random sample: 24 packages (all with native facts except the two
of our repository), 1,472 native axioms and 2,361 uses, with an earlier build (Appendix~\ref{app:repro}). Pooled
rate / per-package median; build time is the ratio of clean-build wall time after to before, pooled /
median. $^a$The 24th, zcash, fails only in its own checks that some theorems keep a native axiom.
$^b$zcash and minidregg fail only in such checks, and codegraff builds with \texttt{KernelFirstLite}.}\label{tab:removalsample}
\end{table}

To measure this without the selection of the corpus, we ran both tools on every package of the random
sample except ours (Table~\ref{tab:removalsample}). Run without its limits, the rewriter leaves
683 native axioms, and 208 of them come from \texttt{bv\_decide}, which
a rewrite to \texttt{decide +kernel} cannot handle (they convert by the pipeline of Section~\ref{sec:bvd}).
Among the rest, 120 belong to facts too expensive for plain kernel evaluation within the per-fact
limits, 101 to rewrites that were reverted because their modules took too long or too much memory to
build, 80 to modules whose checks require the native axioms, and 174 to other causes, mostly
constructs that plain kernel evaluation cannot handle, chiefly iterator-based strings and well-founded copies. Six of the 24 packages check axiom footprints in their sources,
and four require some theorems to keep native axioms (one of them only \texttt{bv\_decide} axioms), for instance with
\verb|#guard_msgs in #print axioms| or with a command that fails when a theorem marked as native
``reaches no native\_decide axiom''. In those projects removing a native axiom is a change their
tests reject, and the variants built without the audit modules all succeed. Without the limits, one small package took
143.5 times as long to build (1.34 to 192.29\,s), because its rewritten facts are expensive in the kernel. With the defaults no
package's build took more than 1.7 times as long; the slowest went from 1.03 to 1.74\,s. The
budget keeps expensive facts native, and the slowdown limit reverted modules in six packages where many
cheap facts added up. The one-import switch fails on the
two packages with axiom checks and on codegraff.

For new code, the linter (\verb|set_option linter.nativeTrust true|) checks each new native fact the same
way. When the static pass finds a reachable blocking constant, it warns about it, although we have not measured
how often such warnings are false. Otherwise, when the kernel proves the fact within the budget, it warns that
\texttt{native\_decide} is unnecessary, with a ``Try this: \texttt{decide +kernel}'' fix. A strict option makes
the second warning an error for continuous integration, and \verb|#native_decide_audit| prints a verdict for
every native fact of a module. On cvc5/logos and lido-srv3 modules the linter added at most 4.4\% to
elaboration time.

\section{Independent checks}\label{sec:checks}

\paragraph{Method.} The supplements and conversions checked in this section were made with an earlier
build (Appendix~\ref{app:repro}). We export kernel theorems with their full dependency closure, using
\texttt{lean4export}~\cite{lean4export} built for the package's toolchain. We then run two checkers
distributed with the Lean~4.35 toolchain: nanoda~0.4.19~\cite{nanoda}, a separate implementation
of the kernel, with the three standard axioms permitted and any other a hard error; and con-ron,
which never reduces proofs. An empty export counts as a failure. We report inputs that con-ron does
not support as declined. Neither checker compares \(T.\mathtt{kernel}\)
with \(T\), so for the supplements we also run a separate statement check. For every
\(T.\mathtt{kernel}\) in a supplement module, a fresh Lean process compares its type with \(T\)'s by
expression equality; when they differ, it adds a theorem with \(T\)'s type and the value
\(T.\mathtt{kernel}\), which Lean's kernel accepts only if the two types are definitionally equal.
It also lists any axioms beyond the standard three, and as a positive control it confirms that
each original \(T\) depends on a non-standard axiom. We did not, however, run Comparator.

\paragraph{Supplements.} We ran \texttt{lake exe ntrust} on cvc5/logos, lido-srv3 and
Humanfia, and checked every module of each supplement separately, because some packages' modules
cannot be imported together. Table~\ref{tab:supp} gives the results. In all three, every
\(T.\mathtt{kernel}\) uses only the standard axioms and every original uses a native axiom. The two
modules con-ron declined exceed its expression arena (cvc5/logos) or use the \texttt{Nat.div} and
\texttt{Nat.mod} definitions of Lean~4.31, which it does not support (lido-srv3). One Humanfia module ran
con-ron out of address space at 64\,GiB and was accepted at 200\,GiB.

\begin{table}[t]\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}\toprule
package & facts & theorems & modules & same / defeq statement & nanoda & con-ron\\\midrule
cvc5/logos & 2,185 & 1,115 & 205 & 1,115 / 0 & 205 & 204 (1 declined)\\
lido-srv3 & 70 & 84 & 9 & 84 / 0 & 9 & 8 (1 declined)\\
Humanfia IChO 2026 & 1,860 & 395 & 34 & 375 / 20 & 34 & 34\\\bottomrule
\end{tabular}
\caption{Kernel supplements (Section~\ref{sec:driver}).
Facts converted; kernel theorems produced; supplement modules; statements expression-identical /
only definitionally equal (all 20 confirmed by the kernel); modules accepted. Humanfia has 407
theorems with native facts; 12 depend on its 4 unconverted facts. Producing the supplements took 25
minutes (cvc5/logos, 24 jobs), 15\,s (lido-srv3, 8 jobs) and 24 minutes (Humanfia, 16 jobs); the
independent checks of the cvc5/logos supplement took 70 minutes on 8 jobs.}\label{tab:supp}
\end{table}

\paragraph{Samples.} For twelve packages, including the three above, we proved a random sample of converted facts again
(seed 20261023) and checked them the same way (Table~\ref{tab:recheck}). The sample sizes were chosen
per package to keep each export within the checkers' memory. Both checkers accepted every sample
they could read. The checker con-ron declined two packages, for the same two reasons as for the
supplements. The two checkers count declarations differently, and we report the counts as printed.

\begin{table}[t]\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{6.3cm}rll}\toprule
package & sample & nanoda (declarations) & con-ron (declarations)\\\midrule
cvc5/logos & 40 & 5,455 & 4,749\\
Humanfia IChO 2026 & 40 & 7,435 & 6,368\\
Strata & 20 & 13,868 & 12,359\\
lido-srv3 & 30 & 1,847 & 1,412\\
cedar-spec & 10 & 719 & 632\\
rs-mca (m31) & 9 & 663 & 548\\
asi-stack-book & 30 & 2,613 & declined\\
sounio & 30 & 1,953 & declined\\
longfellow-zk & 30 & 4,920 & 4,385\\
formal-conjectures & 30 & 4,839 & 4,367\\
clean (with the four primality proofs) & 30 & 4,249 & 3,796\\
TrainVerify (one fact from each of 24 module groups) & 24 & 24 groups accepted & 24 groups accepted\\\bottomrule
\end{tabular}
\caption{Independent checks of random samples of converted facts, made with the build used for the supplements
(Appendix~\ref{app:repro}). The
cvc5/logos exports contain copies built on \texttt{fixFuel} and the lemma
\texttt{fix\_eq\_fixFuel}.}\label{tab:recheck}
\end{table}

\section{Kernel-checked \texttt{bv\_decide} facts}\label{sec:bvd}
A \texttt{bv\_decide} fact states that an LRAT certificate, stored as a string, checks against the
CNF of a bit-blasted goal. The certificate parser uses \texttt{partial} functions and the CNF
construction hashes with opaque constants, so the kernel cannot evaluate these facts as they
stand. We keep the user's theorem and replace the native fact inside its proof by a kernel-checked
proof that the bit-vector expression is unsatisfiable (core's \texttt{BVLogicalExpr.Unsat}), which
is what core's reflection lemma derives from the native fact. As with the supplements, the new theorem is
declared with the original theorem's type.

Core's bit-blaster does not suit kernel evaluation: its and-inverter graph is built with arrays and
hash maps, which the kernel evaluates as lists. On a 16-bit goal with 312 graph nodes, bit-blasting
alone took 34 of the 69\,s that core's pipeline needed to build the CNF. We wrote a bit-blaster for
the kernel instead. It works on lists by structural recursion, builds each repeated word operation once
(so \(x/y\) and \(x \bmod y\) share one divider), and emits Tseitin clauses over node indices. Its
soundness theorem states that if this CNF is unsatisfiable, so is the expression; it covers every
operation of \texttt{bv\_decide}'s expression language, including bit reversal, counting leading
zeros and population count.

An external SAT solver (CaDiCaL) produces an LRAT certificate for this CNF, which is stored as
definitions and is not trusted. The original and the learned clauses sit in one balanced tree. The
kernel first checks the original clauses against the bit-blaster in an in-order pass, and then it checks the
certificate's steps. For large goals the first pass is split: one declaration runs the bit-blaster,
one per segment of 30,000 graph nodes checks well-formedness and agreement, and proved lemmas join
them. Each clause and the partial assignment are pairs of natural-number bitmasks,
so unit propagation uses \texttt{Nat.land}, \texttt{Nat.lor}, \texttt{Nat.xor}, shifts and
subtraction, which the kernel evaluates with GMP. Each step carries its unit literal, computed
outside the kernel and checked with a subset test, because \texttt{Nat.log2} is not accelerated.
The steps are checked in chunks of at most 20,000 hints, one declaration each, and the chunks can
go into separate modules compiled in parallel. The soundness proofs use core's definitions and
lemmas; they depend only on the standard axioms (checked on Lean~4.31, 4.33 and~4.35).

All five \texttt{bv\_decide} facts of the corpus convert (Table~\ref{tab:bvd}). The largest, clean's
ByteDecomposition \texttt{soundness}, has 65,720 clauses and a certificate with 959,442 hints; its
kernel checks take 247\,s (261\,s with solving and preparation) in a process that peaks at 7.8\,GiB.
Split into four modules compiled in parallel, they take 113\,s of wall time. We also ran every \texttt{bv\_decide}
fact of the corpus and the random sample (Section~\ref{sec:sample}), and all 213 convert. They come
from six packages, 188 of them from VeIR and 17 from Radix. In the final run, with the final library
loaded, the 196 facts outside Radix converted again, one process per fact at the limits of
Section~\ref{sec:setup}, except six
VeIR facts. Two of these ran out of time in one process and convert as four modules compiled in parallel
(each limited to 3,600\,s and 48\,GiB); the other four ran out of memory and convert with the split first
pass. Radix pins Lean~4.29, which
the current version of the pipeline does not support. Its 17 facts convert there with two earlier
versions: the one used for this sweep, whose soundness proof built on Lean~4.29 after a small change
and uses only the standard axioms, and one that evaluates core's bit-blaster in the kernel. A fresh process
confirms that each converted fact depends only on the standard axioms, and each rebuilt declaration has the
statement of the original. Where theorems use several facts converted in different modules or packages, those facts
are converted together, in one module, and after these joint runs every rebuilt declaration depends
only on the standard axioms. The checker nanoda
accepts a sample of them, including VeIR's \texttt{Veir.RISCV.Combine} rebuilt over 30 converted
facts (29,187 declarations), and rejects the native originals. A \texttt{bv\_decide} fact inside a
definition yields a rebuilt definition without the axiom, but statements that mention the original
definition, rather than the rebuilt one, still depend on it.

On synthetic goals the first pass costs about 0.5\,ms per clause, and the steps cost about 0.22--0.25\,ms
per hint on the multiplication and division goals of Table~\ref{tab:bvd}, where steps carry many hints.
With the first pass split, a goal with 1.18 million clauses converts at 20.4\,GiB; the declaration that
runs the bit-blaster is then the limit, at about a million graph nodes by extrapolation. Certificates of
about ten million hints take 30--40 minutes; larger ones exhaust memory in the elaborator, which holds
the parsed certificate, before the kernel starts.

\paragraph{A drop-in tactic.} The same pipeline is also a tactic, \texttt{bv\_kdecide}, that can be
written instead of \texttt{bv\_decide}. It runs \texttt{bv\_decide} on a copy of the goal in a scope
whose changes to the environment are discarded, takes the reflected expression from the resulting proof
term, proves its unsatisfiability as above and closes the goal with core's reflection lemma, without adding
a native axiom. Of the 208 \texttt{bv\_decide} axioms that the rewriter left in the random sample
(Section~\ref{sec:remove}), 190 convert this way. Of the other 18, one VeIR axiom is proved by
the project's own tactic, and Radix's 17 axioms stay because of its Lean~4.29 pin. VeIR calls
\texttt{bv\_decide} through a macro of its own, at 247 call sites; changing that macro alone made one
proof module build with 68 kernel-checked uses and no native axiom. On 195 facts of four packages the
tactic took a median of 2.0\,s per fact (90th percentile 53\,s, at most 48 minutes and 16.8\,GiB).
A limit of 60\,s per fact would let a rewrite keep 176 of the 195, for 1,018\,s of added build time.

\begin{table}[t]\centering\small
\begin{tabular}{lrrrr}\toprule
goal & clauses & hints & kernel time & peak memory\\\midrule
clean \texttt{not64\_eq\_sub} & 2 & 2 & 0.05\,s & 2.6\,GiB\\
clean \texttt{And8} / \texttt{Or8} & 1,187 / 1,205 & 7,503 / 5,319 & 1.7 / 1.5\,s & 2.9\,GiB\\
\begin{tabular}[t]{@{}l@{}}asi-stack-book\\\texttt{admitted\_layer\_contract\_is\_complete}\end{tabular} & 1,424 & 840 & 0.8\,s & 1.6\,GiB\\
clean ByteDecomposition \texttt{soundness} & 65,720 & 959,442 & 247\,s & 7.8\,GiB\\\midrule
\((x \mathbin{\&} y) + (x \mathbin{|} y) = x + y\), 1,024 bits & 73,697 & 232,083 & 191\,s & \\
\quad 8,192 bits & 589,793 & 1,863,909 & 2,054\,s & 47.9\,GiB\\
\(x \cdot y = y \cdot x\), 9 bits & 3,161 & 5,865,891 & 1,352\,s & \\
\(x \cdot (y \cdot z) = (x \cdot y) \cdot z\), 7 bits & 3,587 & 9,040,986 & 2,006\,s & \\
\((x / y) \cdot y + x \bmod y = x\), 12 bits & 8,909 & 5,639,962 & 1,380\,s & \\\bottomrule
\end{tabular}
\caption{Kernel-checked \texttt{bv\_decide} goals: the corpus's five facts, then synthetic goals. Kernel
time is the first pass plus the certificate steps (single first-pass declaration); one core, on a shared
machine. Peak memory is the maximum resident size of the process and is given for the rows where the
process checked one goal.}\label{tab:bvd}
\end{table}

\section{Comparison with hand-built kernel versions}\label{sec:inhouse}
Many of our published results use \texttt{native\_decide}, and for most of them we later built kernel-checked
versions by hand: we rewrote the decision procedures for the kernel, generated check modules from the
certificates and built the modules in shards. By their build records, the hand-built versions of 23 results
took about 1.03 million CPU-hours; nineteen of them prove the published bounds, and four prove only a weaker
bound or a part (the artifact lists them with their sources). About half of this time went into one of them, the
kernel-only proof that the rank of \(3\times3\) matrix multiplication over \(\mathbb{F}_2\) is 23~\cite{rank333}. We ran
the converter on the native versions of most of them, though not of the rank result and seven others, and of some
results without a hand-built version, at the
limits of Section~\ref{sec:setup} and again at 3,600\,s and 96\,GiB for the facts that ran out of time or memory, and compared
the outcome with the hand-built versions (Table~\ref{tab:inhouse} in Appendix~\ref{app:inhouse}). Where a class of facts was too large to
run in full, we ran a sample, and we count the facts of a sampled class that we did not run as unconverted.

\paragraph{A light theorem.} Theorem~1.1 of the quantum error-correction paper~\cite{qec} has 61 native
facts, and all of them convert. On the same machine and toolchain, the native checks of the theorem took
0.07 CPU-hours, its hand-written kernel version took 1.61 and the conversion took 1.68. The hand-written version
evaluates the same checking functions with \texttt{decide +kernel}, through 390 check modules and their
aggregator, written by two generators; the conversion needs none of these files. The converted theorem has the original's statement
and uses only the standard axioms, and nanoda checked the 21,775 declarations of its export; con-ron, which
had accepted an earlier conversion of the theorem, aborted on this export after a failed memory allocation.

\paragraph{A heavy proof.} Our proof that sorting networks on 13 inputs need at least 45 comparators,
\(S(13)\ge 45\)~\cite[Theorem~1.1]{sortnets}, rests on 1,724 native facts, and none converted in our 22 probe runs. Its checker keeps
memo tables in \texttt{Std.HashMap}s keyed by byte arrays, whose hash functions are C primitives without a
definition, and the static pass, run on one fact of each class, finds such blocking constants in the classes
that hold 1,684 of the facts. Every fact also reads its certificate data from string literals of up to
64\,MiB. Even with a 32\,GiB stack, the kernel rejected the copies of one fact's fifteen 64\,MiB chunks for
recursion depth, while it accepted its last chunk, of 4.8\,MiB, in 18\,s. Small inputs are expensive too: two test certificates of under
1\,KB take 79 and 99\,s in the kernel, where the native module with all six test checks builds in 1.1\,s. The
hand-built release rewrote the checker over tables of natural-number literals, and a fresh build of it took
8,805.9 CPU-hours over 102,624 modules~\cite{s13}. The search facts of the quantum error-correction paper's
other theorems behave alike. A single head did not finish within an hour, whereas the
hand-built version, which spends 662.3 of its 715.6 CPU-hours on the heads, checks one in 4.3\,s.

So the conversion replaced a hand-built version where the native checking functions were already within the
kernel's reach, in about the hand-built version's CPU time. Facts that search large spaces or read large data
still need checkers written for the kernel, and most of the cost of the hand-built versions lies there. A
probe tells the two apart: for \(S(13)\ge 45\), the static pass and the probe runs took 2.2 CPU-hours.

\section{Related work}\label{sec:related}
Proof by reflection~\cite{boutin} underlies \texttt{decide}. Coq evaluates by compiled code inside
the kernel's conversion check (\texttt{vm\_compute}~\cite{gregoire-leroy},
\texttt{native\_compute}~\cite{boespflug}); proofs that use \texttt{native\_compute} trust the
OCaml compiler in a similar way, and Coq's kernel was given machine integers and persistent arrays
for checking SAT certificates by reflection~\cite{armand10}. HOL4 derives computation theorems by
rewriting (\texttt{computeLib}~\cite{barras}). Isabelle's normalization by evaluation~\cite{aehlig}
runs compiled ML code and admits its results through an oracle, and Isabelle distinguishes
evaluation by the simplifier (\texttt{code\_simp}), which produces theorems, from evaluation by
generated code (\texttt{eval}), which is trusted~\cite{haftmann,codegen}. Candle adds a verified
in-logic computation primitive~\cite{candle}. The four-color theorem~\cite{gonthier} was checked
by Coq's kernel, while Flyspeck's enumeration of tame graphs~\cite{tame} ran through Isabelle's
code generator~\cite{flyspeck}. Primality certificates checked in a proof assistant go back to
Caprotti and Oostdijk~\cite{caprotti} and Gr\'egoire, Th\'ery and Werner~\cite{pocklington};
Isabelle's Archive of Formal Proofs has Pratt certificates~\cite{afppratt}, and Mathlib's
\texttt{norm\_num} decides the primality of small numbers. General recursion in type theory has a
long literature, including the Bove--Capretta method~\cite{bove} and Equations~\cite{equations};
our fuel lemma follows the standard pattern of unfolding a fixpoint a bounded number of times.

\paragraph{SAT certificates.} Verified checking of SAT and SMT certificates (Cruz-Filipe et
al.~\cite{cruz}, Lammich~\cite{lammich}, cake\_lpr~\cite{cakelpr}, SMTCoq~\cite{smtcoq}) is the
model for Section~\ref{sec:bvd}. The tactic \texttt{bv\_decide} runs its verified LRAT checker as compiled
code~\cite{bvdecide}, and so does LRAT-Catcher, which imports large certificates into Lean in
chunks~\cite{lratcatcher}. Mathlib's \texttt{lrat\_proof}~\cite{fromlrat} has Lean's kernel check an
LRAT proof through a proof term built step by step. Two recent prototypes evaluate a checker in
Lean's kernel. LratK~\cite{lratk} is an RUP checker with a bitset assignment and a soundness proof.
The prototype lean-dedep~\cite{dedep} translates \texttt{bv\_decide}'s whole pipeline into a non-dependent
program with a generated proof relating the two; its tactic \texttt{in\_kernel bv\_decide} proves
\(x \cdot 3 = x + x + x\) for 6-bit \(x\) in 48\,s, and the 16-bit case does not finish within ten
minutes. Our pipeline differs in its bit-blaster written for the kernel, its clauses stored as bitmask
pairs with unit witnesses, and its chunks in separate modules. On the same goal, with the same
settings (one thread, a 40\,GiB address-space limit) but on a different machine, it takes 1.1\,s for
the whole file at 6 bits, 2.3\,s at 16 bits, 12\,s at 64 bits and 651\,s at 1,024 bits.

\paragraph{Lean.} Core Lean~4~\cite{lean4} offers \texttt{decide +kernel}, the fuel-based
\texttt{WellFounded.Nat.fix}, and \texttt{cbv}/\texttt{decide\_cbv}, which rewrite with equation
lemmas and therefore also handle well-founded definitions, more slowly. A core issue
(\#5806~\cite{issue5806}) plans to rewrite recursive functions into \texttt{Nat.rec} with large
fuel, and Mathlib has fuel rewrites for individual functions. The prototype lean-dedep~\cite{dedep} also proves, by
the same induction from \texttt{WellFounded.fix\_eq} as our fuel lemma, that a well-founded fixpoint
whose relation is bounded by a natural-number measure equals \texttt{WellFounded.Nat.fix}; our
lemma needs no measure, because after \(2^{64}\) unfoldings it falls back to
\texttt{WellFounded.fix}. Parth Shastri proposed a lazily generated accessibility proof inside
\texttt{WellFounded.fix} itself (PR~\#9944~\cite{pr9944}, not merged). For removing the tactic,
ReplaceNativeDecide~\cite{replacend} is a prompt for AI agents that replaces individual uses with
conventional proofs, and the \texttt{repair\_proofs} tool of AXLE~\cite{axle} replaces
\texttt{native\_decide} by \texttt{decide +kernel} within a submitted file, keeping the original
where the kernel fails. Mathlib's linter~\cite{mathliblint} flags every use of the tactic.
The tool lean4checker~\cite{lean4checker} re-checks environments with Lean's own kernel; nanoda~\cite{nanoda}
and con-ron~\cite{conron} are independent implementations, and Lean4Lean~\cite{lean4lean}
reimplements the kernel in Lean, closely following the C++ one. SafeVerify~\cite{safeverify},
Comparator~\cite{comparator} and \texttt{lake check} are gates that refuse native axioms. We know
of no other tool that converts the existing native facts of whole projects without editing them,
or of an earlier measurement of what prevents conversion.

\section{Discussion}\label{sec:discussion}

\paragraph{For authors of verified software.} Where the kernel proves a fact, \texttt{decide +kernel} is the
better choice. The constructs in
Table~\ref{tab:classes} make facts unconvertible with current core: code that goes through the
metaprogramming layer, transcendental \texttt{Float} functions and other primitives that exist only as
compiled code, and the certificate parser of \texttt{bv\_decide}. The platform word size behind \texttt{USize}
and \texttt{HashMap} blocks only results that depend on it (Section~\ref{sec:retries}). Data
stored as \texttt{String} and parsed at check time no longer blocks evaluation, but the parse can cost more
memory than the check is worth. Decidability instances obtained by a cast, such
as \verb|simp <;> infer_instance|, block kernel evaluation; \texttt{decidable\_of\_iff} avoids the cast,
since its proof is never evaluated. Native facts inside instances should carry certificates.

\paragraph{For Lean core.} Defining \texttt{List.toByteArray} by the one-step version that copies use
(Section~\ref{sec:external}) would make kernel evaluation of string literals linear in core itself. Linear
evaluation is not enough for very long literals, which unfold to lists of characters as deep as the literals
are long: the kernel ran out of recursion depth on the 64\,MiB literals of Section~\ref{sec:inhouse}. Lemmas
that characterize \texttt{String.replace} and the other pattern-generic string functions by lists would let
proved replacements reach every pattern type, and iterator state types the kernel can see through would make
iterator-based string functions convertible without replacements. Logical definitions for the hash primitives
would unblock \texttt{HashMap} keyed by strings, and arrays that the kernel evaluates without going through
lists would let core's \texttt{bv\_decide} pipeline run in the
kernel and make arrays built by repeated \texttt{push} cheap to build. None of these changes reaches Strata's
\texttt{partial} parser, unsafe implementations and \texttt{partial\_fixpoint}.

\paragraph{Limitations.}
\begin{itemize}
\item The corpus is selected, and the random sample comes from a code-search frame
  (Section~\ref{sec:sample}). Neither counts facts in modules that did not build or that name no native
  tactic, such as uses through a project's macro.
\item The retries, options and add-ons were developed against the failures of the baseline run, in the corpus
  and in the random sample, so the final run measures them on the packages they were built for, not on unseen
  ones.
\item The time and memory limits are fixed, and heavy facts may convert with more resources; the options and
  add-ons ran without a heavy pass (Table~\ref{tab:ext}).
\item Supplements do not rebuild theorems of modules that name no native tactic (Section~\ref{sec:driver}).
\item The independent checks of Section~\ref{sec:checks} were made with earlier builds and do not cover
  every conversion of the final run.
\item The source rewriter does not rewrite uses inside macro definitions, and neither removal tool handles
  \texttt{bv\_decide} (Section~\ref{sec:bvd}).
\item The evidence for robustness to PR~\#14892 is indirect: no package of the corpus could be built on a
  toolchain that contains it (Section~\ref{sec:durable}).
\end{itemize}

\section{Conclusion}\label{sec:conclusion}
Most native facts in the packages we studied never needed compiled evaluation: Lean's kernel re-proves them
as they are, so \texttt{decide +kernel} would have served for them, including the facts inside definitions. Proved replacements and cast-free instances, which add nothing to what a proof trusts, emptied the
corpus's classes of iterator-based string functions and of casts, and what still fails is mostly computation
that is large for the kernel. The changes to core in Section~\ref{sec:discussion} would bring more of it within
reach; for the heaviest computations, as on our published results, checkers written for the kernel remain
necessary. Two of our earlier papers describe how to write them~\cite[Section~5]{fivebody},~\cite[Section~4]{lean4body}. A probe with the converter is cheap, so a project can learn which of its facts need such checkers
before writing any.

\appendix
\section{Repositories}\label{app:repos}
\footnotesize
\begin{tabular}{lll}\toprule
package & repository and commit & status\\\midrule
TrainVerify & \texttt{Tianshi-Xu/tainverify\_lean} 9cfbfc78048e & studied\\
cvc5/logos & \texttt{cvc5/logos} 4cd3a10e302a & studied\\
Humanfia IChO 2026 & \texttt{humanfia/hoa} 1c918ec9a96c & studied\\
formal-conjectures & \texttt{google-deepmind/formal-conjectures} c83a94d785d0 & studied\\
longfellow-zk & \texttt{longfellow-zk/longfellow-zk} de5f9490c3d8 & studied\\
BerryEsseen & \texttt{CoolRmal/BerryEsseen} bfb22608ad18 & studied\\
asi-stack-book & \texttt{corbensorenson/asi-stack-book} 5ae6da1ef0b6 & studied\\
Strata & \texttt{strata-org/Strata} 649cba18f6f7 & studied\\
clean & \texttt{Verified-zkEVM/clean} 1a6c28426372 & studied\\
rs-mca & \texttt{przchojecki/rs-mca} 93fba1be3f32 & studied\\
sounio & \texttt{Sounio-lang/sounio} 3ef3dbaa6e94 & studied\\
lido-srv3 & \texttt{lfglabs-dev/lido-srv3-proof-closure} 2a182aa1d9fa & studied\\
cedar-spec & \texttt{cedar-policy/cedar-spec} c9a03407a96a & studied\\
aks & \texttt{girving/aks} c7fb62ed80a4 & studied\\
sorting-network & \texttt{VarunVejalla/sorting-network} aad4ffcef720 & studied\\
aeneas & \texttt{AeneasVerif/aeneas} 74aabd52f770 & studied\\\midrule
FX & \texttt{GrigoryEvko/FX} e01b6e40bb6c & no native facts\\
evm-asm & \texttt{Verified-zkEVM/evm-asm} 7e65e4d02471 & no native facts\\
brill-noether & \texttt{npflueger/brill-noether-graphs} 68c6891b0a99 & no native facts\\
tengoku & \texttt{competemath/tengoku} 1487abe2fe69 & no native facts\\
alphaproof-nexus & \texttt{google-deepmind/alphaproof-nexus-results} 0647711a7118 & no native facts\\
ternary-goldbach & \texttt{gersh/ternary-goldbach-lean} 27df23af6a71 & none in built modules\\
program\_guide & \texttt{lusing/program\_guide} b5eadb6b4c8a & no native facts\\
sparkle & \texttt{Verilean/sparkle} 1614cee83ac5 & no native facts\\
ArkLib & \texttt{Verified-zkEVM/ArkLib} d023c5d31d76 & no native facts\\
UFT & \texttt{iarnoldy/UFT} a90ce55c5773 & did not build\\
tetrasemaphore & \texttt{IT-Help-San-Diego/tetrasemaphore} 833c2438fc3e & did not build\\
veil & \texttt{verse-lab/veil} 02791b2d1576 & did not build\\
FloatLib & \texttt{lean-dojo/FloatLib} 1f5771b3e36a & did not build\\
llm-rust-lean-pipeline & \texttt{tobiaskrogh-ship-it/llm-rust-lean-pipeline} 89b8ef6d0a0c & did not build\\\bottomrule
\end{tabular}
\normalsize

\section{Reproducibility}\label{app:repro}
The library is available as a Lake package at \url{https://github.com/tejasvi/native-trust}.
The artifact (version 1.1.0, doi:10.5281/zenodo.23818393) holds the library, the add-ons, the tests with their expected
outputs, the drivers and aggregators, the per-fact results of every run cited here and the logs of the facts
that did not convert, the supplements and checker outputs, the sample frame and the script that draws the
sample (seed 20261023), and an index that gives, for each number in this paper, the files and the command that
reproduce it.

Source manifests are SHA-256 digests over the per-file digests of the library and Lake files. The library in
the artifact, \texttt{6b378a8e}, is the final library. It produced the final run of Section~\ref{sec:study}
with its options, add-ons, sharding, ablation and label check, the re-run of 196 \texttt{bv\_decide} facts
in Section~\ref{sec:bvd}, and the runs of Section~\ref{sec:inhouse}. For the final run it was built for each
of the 26 toolchains that the packages pin. On Lean~4.27--4.29, whose core lacks lemmas from which the
string replacements are proved and keeps \verb|@[csimp]| equations in an older table, the module with these
replacements and the module that looks up \verb|@[csimp]| equations are replaced by stubs, so the string
replacements and the \texttt{csimp} option are not available there; of the packages with facts
that the final run does not convert, this concerns aks, sorting-network and Radix (32 facts). In the final
run the checks of a package ran in groups that shared a
memory limit, with the same per-fact limits as the baseline run; a check stopped by that shared limit rather
than by its own limit was re-run alone, and only the re-run, which the artifact records, counts.

Earlier builds produced the baseline run, the supplements and the sampled re-checks of
Section~\ref{sec:checks}, and the measurements of Section~\ref{sec:remove}. The build used for the
supplements, the sampled re-checks and the baseline run's ablation and random sample has the fuel route
without its retry; only its library modules were kept, so its manifest cannot be recomputed. In the baseline
run, a later build with the retry ran cvc5/logos, Strata and formal-conjectures, and two older builds ran the
other 13 corpus packages; the older ones differ from the first in the treatment of well-founded recursion and
in the triage, the step that decides where the evaluation cap applies. In the baseline run, a process that the
machine stopped for lack of memory counts as the fact's memory failure. The trial of string replacements in the
first attempt (Section~\ref{sec:classes}) comes from a work build that was not adopted. The artifact keeps the
library sources of the builds described here, except the two older ones, under their manifests, with the runs
that used them (\texttt{study/library\_versions}).

\section{More on our published results}\label{app:inhouse}
Table~\ref{tab:inhouse} lists the main results of Section~\ref{sec:inhouse}. Our 3SUM/APSP result~\cite{fg3sum}
behaves like Theorem~1.1 of the quantum error-correction paper (Section~\ref{sec:inhouse}), from the other side: its kernel version had rewritten the checker, in a
163-line file that also proves the rewrite equal to the original, and the converter proves the 11 native
facts about the original checker in about the same time (52\,s against 42.8\,s, as sums of per-module wall
times). Our paper on range-criterion counterexamples to the PPT\(^2\) conjecture~\cite{ppt2} had no kernel
version; 573 of the 998 native theorems that it cites now have kernel-checked versions. We also ran 97 facts
from thirteen further results, nine of which have hand-built versions, and 3 converted. We did not run our Lean proof
of \(S(14)\ge 50\)~\cite[Theorem~1.4]{sortnets}, which takes tables of lower bounds certified outside Lean as
hypotheses~\cite{s14lean}. Its modules, which include a version of one part that Lean's kernel checks without
compiled code, took 1,274.5 CPU-hours to build. For nine results we
ran, on copies of the modules, the library's tactic \texttt{kdecide}, which proves a goal by the same procedure
as the driver, with compiled code switched off.

\begin{table}[!ht]\centering\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrrrrr}\toprule
 & native & facts & theorems & \multicolumn{3}{c}{CPU-hours}\\
result & facts & converted & converted & native & NativeTrust & hand-built\\\midrule
\multicolumn{7}{l}{\emph{with a hand-built kernel version}}\\
QEC threshold, Theorem 1.1$^a$ & 61 & 61 & 1 of 1 & 0.07 & 1.68 & 1.61\\
QEC threshold, all theorems & 634 & 77$^b$ & 1 of 16 & 17.2 & 9.4$^b$ & 715.6\\
sorting networks, \(S(13)\ge 45\) & 1,724 & 0$^c$ & 0 of 1 & 1,185 & 2.2$^c$ & 8,805.9\\
six-body central configurations & 546$^d$ & 56 & 18 of 97 & -- & 11.1 & 1,178.3\\
3SUM/APSP lower bounds & 11 & 11 & 14 of 14 & $<$0.01 & 0.01 & 0.01\\
Hamming-cube Poincar\'e constant & 3 & 2 & 0 of 4 & $<$0.01 & 1.26 & 0.33\\\midrule
\multicolumn{7}{l}{\emph{without one}}\\
PPT\(^2\) counterexamples, core & 751 & 540 & 543 of 770 & 0.70 & 20.1 & --\\
PPT\(^2\) counterexamples, rows & 1,039$^e$ & 271 & 304 of 1,219 & 4.11 & 27.0 & --\\\bottomrule
\end{tabular}
\caption{NativeTrust on our published results that use \texttt{native\_decide}. The native column counts the
native check modules alone for Theorem~1.1, 3SUM/APSP and the Hamming cube, and otherwise the whole native
build, as recorded in the release for \(S(13)\ge 45\). Hand-built versions are as recorded in their
releases; for the quantum error-correction paper, the kernel part of Theorems 1.2 to 8.1. $^a$All columns
measured on the same machine. $^b$525 of the 541 search facts were not run after 16 sampled ones timed out;
NativeTrust's CPU-hours cover the facts that were run. $^c$22 probe runs, and the static pass on one fact
of each class. $^d$In the modules that build; the native headline theorem has 3,158. $^e$679 run, those of the
cited theorems first.}\label{tab:inhouse}
\end{table}

\end{document}